\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Near-resolvable designs on q^2+1 points with blocks of size q for every odd prime power q},
  pdfauthor={Christopher Nelson}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\cl}[1]{[#1]}
\newcommand{\conj}[1]{\overline{#1}}

\title{\textbf{Near-resolvable designs on $q^2+1$ points with blocks of size $q$ for every odd prime power $q$}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every odd prime power $q$ we construct a simple near-resolvable $2$-$(q^2+1,q,q-1)$ design. In each of $q^2+1$ rounds one point is omitted and the others form $q$ blocks of size $q$. Each point is omitted once, each pair occurs in $q-1$ blocks and no block repeats. This includes $(290,17,16)$, listed as unknown by Abel in 2017 when he reported an error in the earlier proof for odd prime powers. On an elliptic quadric in $\mathrm{PG}(3,q)$ we choose one tangent line at each point $P$ by a formula over the field of order $q^4$. The polar planes of the other $q$ points on this line cut out circles that touch at $P$. Removing $P$ gives the blocks of its round. The chosen lines cover each point off the quadric in one square class of the quadratic form twice and each point in the other class zero times. This gives the pair count. The proof uses no computer. We include programs to build and check examples and link to a formal proof in Lean~4 with Mathlib. AI systems did the work. No person has checked it.
\end{abstract}

\section{The result}
\label{sec:intro}

\begin{definition}
\label{def:nrb}
Let $v>k\ge 2$ be integers. A \emph{near-resolvable $2$-$(v,k,k-1)$ design}, also written $(v,k,k-1)$ NRB, consists of a set $X$ of $v$ points and a family of $k$-subsets of $X$, called blocks, such that
\begin{enumerate}[label=(\roman*),nosep]
\item every two distinct points lie together in exactly $k-1$ blocks, and
\item the blocks can be partitioned into classes, each of which is a partition of $X\setminus\{x\}$ for some point $x$.
\end{enumerate}
The design is \emph{simple} if no two blocks of the family are equal as sets.
\end{definition}

This is the definition used by Abel~\cite{abel}: a $(v,k,\lambda)$ BIBD that is a $(k,\lambda)$-frame of type $1^v$, here with $\lambda=k-1$. Counting gives $v\equiv 1\pmod k$. A point lies in $v-1$ blocks and there are $v(v-1)/k$ blocks, so there are exactly $v$ classes, each with $(v-1)/k$ blocks, and every point is the missing point of exactly one class. One may picture $v$ players and $v$ rounds: in each round one player rests and the others play in groups of $k$, every player rests once, and every two players share a group $k-1$ times.

\begin{theorem}
\label{thm:main}
For every odd prime power $q$ there exists a simple near-resolvable $2$-$(q^2+1,q,q-1)$ design.
\end{theorem}

\begin{corollary}
\label{cor:290}
There exist a simple $(82,9,8)$ NRB and a simple $(290,17,16)$ NRB.
\end{corollary}

\paragraph{What was known.}
Abel~\cite[p.~26]{abel} reports that the proof for odd prime powers in Furino~\cite[Lemma~2.8]{furino} and in Furino, Miao and Yin~\cite[Theorem~2.6.30]{fmy} was incorrect. He lists both $(82,9,8)$ and $(290,17,16)$ as unknown and points out that earlier bounds for $k=9$ and $k=17$ assumed the existence of these designs. Thus the existence statement of Theorem~\ref{thm:main}, without the word ``simple'', has been in print since 1995. For even prime powers $q=2^n$, Tran van Trung~\cite{trung} constructed near-resolvable $2$-$(2^{2n}+1,2^n,2^n-1)$ designs from inversive planes of even order. For $q=3,5,7$ the parameters $(10,3,2)$, $(26,5,4)$ and $(50,7,6)$ fall under the existence results for $k=3,5,7$ that Abel recalls on the same page, so for them Theorem~\ref{thm:main} gives only another construction. For $q=9$, the order $v=82$ is one of the $26$ possible exceptions that remain for $k=9$ in~\cite[Lemma~6.7 and Table~3]{abel}. A simple $(82,9,8)$ NRB with a different construction, a design invariant under a group of translations with one fixed point, has been public since 23 December 2026 in a repository of the present author~\cite{nine}, which gives designs for all $26$ of those orders. So the case of $82$ points in Corollary~\ref{cor:290} is not new here either. For comparison, a cyclic $(k^2+k+1,k,k-1)$ NRB exists for every prime power $k$; it comes from a projective plane of order $k$~\cite[Lemma~2.11]{abel}.

\paragraph{What is new.}
We give a uniform construction and a proof of Theorem~\ref{thm:main} using the two square classes of $\F_q^*$. The key step is to choose a parallel class at each point so that every circle in one of two families occurs exactly twice (Lemma~\ref{lem:twice} and Remark~\ref{rem:circles}). We searched arXiv, zbMATH, Crossref, Hexagon and the web on 23 December 2026. On 28 December we searched arXiv, Crossref, OpenAlex, Hexagon and the web for related work. We found no earlier independent proof for all odd prime powers or construction of a $(290,17,16)$ NRB. We claim no priority (see Section~\ref{sec:limits}).

\section{The construction}
\label{sec:construction}

Throughout, $q$ is an odd prime power and $F=\F_q$.

\paragraph{Fields.}
Choose a nonsquare $\delta\in F^*$ and let $K=F(i)$ with $i^2=\delta$, a field with $q^2$ elements. Every element of $F^*$ is a square in $K$: the group $K^*$ is cyclic of order $q^2-1$, its squares are the subgroup of order $(q^2-1)/2$, and $F^*$ is the subgroup of order $q-1$, which divides $(q^2-1)/2$ because $q+1$ is even. Choose a nonsquare $D\in K^*$; then $D\notin F$. Let $L=K(w)$ with $w^2=D$, a field with $q^4$ elements, which we regard as a vector space of dimension $4$ over $F$. For $a,b\in F$ write $\pi(a+bi)=b$; the map $\pi\colon K\to F$ is $F$-linear with kernel $F$.

For $x=a+bw$ with $a,b\in K$ let $\conj{x}=a-bw$. This is the nontrivial automorphism of $L$ that fixes every element of $K$, namely $x\mapsto x^{q^2}$. Put
\[
  N(x)=x\conj{x}=a^2-Db^2\in K,\qquad
  Q(x)=\pi(N(x)),\qquad
  B(x,y)=\tfrac12\,\pi(x\conj{y}+\conj{x}y)
\]
for $x,y\in L$. Here $x\conj y+\conj x y$ is fixed by conjugation, so it lies in $K$. The map $B$ is a symmetric $F$-bilinear form on $L$ with $B(x,x)=Q(x)$, hence $Q(x+y)=Q(x)+Q(y)+2B(x,y)$. We call $x,y$ \emph{orthogonal} if $B(x,y)=0$, and write $z^\perp=\{y\in L: B(z,y)=0\}$. The form is nondegenerate: for $x\ne 0$ and $y=xi/N(x)$ we get $x\conj y=\conj x y=i$, so $B(x,y)=1$.

Since $N(x)=x^{q^2+1}$ and $L^*$ is cyclic of order $q^4-1$, the map $N\colon L^*\to K^*$ is a surjective homomorphism, and each element of $K^*$ is the norm of exactly $q^2+1$ elements.

\paragraph{Points.}
For $x\in L\setminus\{0\}$ let $\cl{x}=\{\lambda x:\lambda\in F^*\}$, a point of the projective space $\mathrm{PG}(L)\cong\mathrm{PG}(3,q)$. The \emph{players} are the points $\cl x$ with $Q(x)=0$, that is, with $N(x)\in F^*$. There are $(q-1)(q^2+1)$ vectors with norm in $F^*$, so there are exactly $q^2+1$ players.

Let $\cl x$ be a player. For $\lambda\in F^*$ we have $N(\lambda x)=\lambda^2N(x)$, and exactly one of the classes $(F^*)^2$, $\delta(F^*)^2$ contains $N(x)$. So $\cl x$ contains exactly two vectors whose norm is $1$ or $\delta$, and they are negatives of each other. We call them the \emph{normalised representatives} of the player. For a normalised representative $x$ put
\[
  \beta(x)=\begin{cases}1&\text{if }N(x)=1,\\ i&\text{if }N(x)=\delta,\end{cases}
  \qquad\text{so that } N(x)=\beta(x)^2 .
\]

\paragraph{Rounds.}
Let $P$ be a player, $x$ one of its normalised representatives and $\beta=\beta(x)$. Put
\[
  u=\frac{xw}{\beta},\qquad z_t=u+tx=\frac{x\,(w+\beta t)}{\beta}\quad(t\in F).
\]
For each $t\in F$ the \emph{block} $A_{P,t}$ is the set of all players $\cl y\ne P$ with $B(z_t,y)=0$. The \emph{round} at $P$ is the family $A_{P,t}$, $t\in F$. Replacing $x$ by $-x$ replaces every $z_t$ by $-z_t$, so the blocks depend only on $P$ and $t$.

The design $\mathcal D_q$ has the $q^2+1$ players as points and the $q(q^2+1)$ blocks $A_{P,t}$, indexed by the pairs $(P,t)$. Theorem~\ref{thm:main} follows from:

\begin{theorem}
\label{thm:design}
For every player $P$ the blocks $A_{P,t}$, $t\in F$, are $q$ sets of size $q$ that partition the players other than $P$. Every two distinct players lie together in exactly $q-1$ of the blocks $A_{P,t}$. If $(P,t)\ne(P',t')$ then $A_{P,t}\ne A_{P',t'}$.
\end{theorem}

\section{Proof}
\label{sec:proof}

\begin{lemma}
\label{lem:nonorth}
Two distinct players are never orthogonal. Consequently a projective line contains at most two players.
\end{lemma}

\begin{proof}
Let $\cl x,\cl y$ be players with $B(x,y)=0$ and put $z=y/x$. Then $N(z)=N(y)/N(x)\in F^*$. Also $x\conj y+\conj x y=N(x)(\conj z+z)$, so $0=B(x,y)=\frac12\pi\bigl(N(x)(z+\conj z)\bigr)$, and since $N(x)\in F^*$ this says $s=z+\conj z\in F$. Thus $z$ is a root of $T^2-sT+N(z)\in F[T]$. A polynomial of degree two over $F$ has its roots in the field with $q^2$ elements, which is $K$. So $z\in K$, hence $\conj z=z$ and $2z=s\in F$. Therefore $y\in F^*x$ and $\cl y=\cl x$.

If $\cl x\ne\cl y$ are players, then $Q(ax+by)=2ab\,B(x,y)$ for $a,b\in F$, and $B(x,y)\ne0$. So the only players on the line through $\cl x$ and $\cl y$ are these two.
\end{proof}

\begin{lemma}
\label{lem:line}
In the notation of the construction: $x$ and $u$ are linearly independent over $F$, $B(x,u)=0$, and for every $t\in F$
\[
  N(z_t)=\beta^2t^2-D,\qquad Q(z_t)=c,\qquad\text{where } c=-\pi(D)\ne 0 .
\]
The points $\cl{z_t}$, $t\in F$, are pairwise distinct, and $B(z_t,x)=0$.
\end{lemma}

\begin{proof}
We have $u/x=w/\beta\notin K$, which gives independence. If $z_t=\lambda z_{t'}$ with $\lambda\in F$, then comparing the coefficients of $u$ and of $x$ gives $\lambda=1$ and $t=t'$; so the points $\cl{z_t}$ are distinct. Since $\beta\in K$, $\conj u=-\conj x w/\beta$, so $x\conj u+\conj x u=0$ and $B(x,u)=0$. Next $N(w+\beta t)=(\beta t+w)(\beta t-w)=\beta^2t^2-D$, and $N(x)=\beta^2=N(\beta)$ because $\beta\in K$; so $N(z_t)=N(x)N(w+\beta t)/N(\beta)=\beta^2t^2-D$. As $\beta^2\in\{1,\delta\}\subset F$, we get $Q(z_t)=-\pi(D)$, which is not zero because $D\notin F$. Finally $B(z_t,x)=B(u,x)+tQ(x)=0$.
\end{proof}

\begin{lemma}
\label{lem:plane}
Let $z\in L$ with $Q(z)\ne 0$ and let $\cl x$ be a player with $B(z,x)=0$. Then $z^\perp$ contains exactly $q+1$ players.
\end{lemma}

\begin{proof}
Let $H=z^\perp$. Since $Q(z)\ne0$, $L=Fz\oplus H$ is an orthogonal sum and $B$ is nondegenerate on the three-dimensional space $H$. As $x\in H$ is not zero there is $g'\in H$ with $B(x,g')=1$. Put $g=g'-\frac12Q(g')x$; then $B(x,g)=1$ and $Q(g)=Q(g')-Q(g')B(g',x)=0$. The form is nondegenerate on the span of $x,g$, so $H$ is the orthogonal sum of this span and a line $Fe$ with $Q(e)\ne0$. For $a,b,d\in F$,
\[
  Q(ax+bg+de)=2ab+Q(e)d^2 .
\]
A zero with $b=0$ has $d=0$ and gives the player $\cl x$. The zeros with $b=1$ are the $q$ vectors with $d\in F$ arbitrary and $a=-Q(e)d^2/2$. So $H$ contains $q+1$ players.
\end{proof}

\begin{proof}[Proof of the first claim of Theorem~\ref{thm:design}]
Let $P=\cl x$ with $x$ normalised, and let $\cl y\ne P$ be a player. By Lemma~\ref{lem:nonorth}, $B(x,y)\ne0$. Now $B(z_t,y)=B(u,y)+tB(x,y)$ vanishes for exactly one $t\in F$, namely $t=-B(u,y)/B(x,y)$. So every player other than $P$ lies in exactly one block of the round at $P$. By Lemmas~\ref{lem:line} and~\ref{lem:plane}, $z_t^\perp$ contains $P$ and exactly $q$ other players, so each block has size $q$.
\end{proof}

Call a point $\cl z$ of $\mathrm{PG}(L)$ \emph{eligible} if $Q(z)\in c\,(F^*)^2$. This does not depend on the representative, because $Q(\lambda z)=\lambda^2Q(z)$. An eligible point has exactly two representatives $z$ with $Q(z)=c$, since $\lambda^2c=c$ forces $\lambda=\pm1$. By Lemma~\ref{lem:line} every point $\cl{z_t}$ of every round is eligible.

\begin{lemma}
\label{lem:twice}
For every eligible point $Z$ there are exactly two pairs $(P,t)$, with $P$ a player and $t\in F$, such that $Z=\cl{z_t}$ in the round at $P$. They have different players $P$.
\end{lemma}

\begin{proof}
Fix $z$ with $Z=\cl z$ and $Q(z)=c$. Let $(P,t)$ be a pair with $\cl{z_t}=Z$, where $z_t$ is formed from a normalised representative $x$ of $P$. As $Q(z_t)=c=Q(z)$, we have $z_t=\pm z$; and since $-x$ gives $-z_t$, exactly one of the two normalised representatives of $P$ gives $z_t=z$. Call it $x$, and put $\beta=\beta(x)$; then
\[
  \beta\in\{1,i\},\quad t\in F,\quad x\in L,\quad N(x)=\beta^2,\quad x\,(w+\beta t)=\beta z .
\]
Conversely, if a triple $(\beta,t,x)$ satisfies these five conditions, then $x$ is a normalised representative of the player $P=\cl x$ with $\beta(x)=\beta$, and the pair $(P,t)$ has $z_t=z$. So the pairs $(P,t)$ in question correspond one to one to these triples. Given $\beta$ and $t$, the last equation has the unique solution $x=\beta z/(w+\beta t)$; note $w+\beta t\ne0$ as $w\notin K$. This $x$ satisfies $N(x)=\beta^2$ if and only if $N(z)=N(w+\beta t)=\beta^2t^2-D$, that is, if and only if
\[
  \beta^2t^2=\gamma,\qquad\text{where } \gamma=N(z)+D .
\]
Here $\pi(\gamma)=Q(z)+\pi(D)=c-c=0$, so $\gamma\in F$. If $\gamma\ne0$, exactly one of $\gamma$ and $\gamma/\delta$ is a nonzero square in $F$; for that one value of $\beta$ there are two solutions $t$, and for the other none. If $\gamma=0$, each of $\beta=1$ and $\beta=i$ has the single solution $t=0$. In both cases there are exactly two pairs $(\beta,t)$, hence exactly two pairs $(P,t)$. By Lemma~\ref{lem:line} the points $\cl{z_t}$ of one round are distinct, so the two pairs belong to different players.
\end{proof}

\begin{lemma}
\label{lem:half}
Let $\cl x\ne\cl y$ be players and $W=\{p\in L:B(p,x)=B(p,y)=0\}$. Then $W$ has dimension two, contains no player, and exactly $(q+1)/2$ of its $q+1$ projective points are eligible.
\end{lemma}

\begin{proof}
On the span of $x$ and $y$ the form has Gram matrix $\bigl(\begin{smallmatrix}0&b\\b&0\end{smallmatrix}\bigr)$ with $b=B(x,y)\ne0$ by Lemma~\ref{lem:nonorth}. So this span is nondegenerate, $L$ is its orthogonal sum with $W$, and $W$ is a nondegenerate space of dimension two. A player $\cl p$ with $p\in W$ would be orthogonal to $\cl x$, hence equal to it by Lemma~\ref{lem:nonorth}, but $x\notin W$. So $Q$ has no nonzero zero on $W$.

Take an orthogonal basis $e_1,e_2$ of $W$; then $Q(re_1+se_2)=\alpha\,(r^2-ms^2)$ with $\alpha=Q(e_1)\ne0$ and $m=-Q(e_2)/Q(e_1)$. If $m$ were a square in $F$, there would be a nonzero zero. So $m$ is a nonsquare and $r^2-ms^2$ is the norm of $r+s\sqrt m$ from $F(\sqrt m)$ to $F$, which takes every value of $F^*$ exactly $q+1$ times. The set $c\,(F^*)^2$ has $(q-1)/2$ elements, so $W$ contains $(q+1)(q-1)/2$ vectors $p$ with $Q(p)\in c\,(F^*)^2$, and they form $(q+1)/2$ projective points.
\end{proof}

\begin{proof}[Proof of the remaining claims of Theorem~\ref{thm:design}]
For a pair $(P,t)$ let $C_{P,t}$ be the set of all players in $z_t^\perp$. Then $P\in C_{P,t}$ and $A_{P,t}=C_{P,t}\setminus\{P\}$.

\emph{Pairs.} Let $\cl x\ne\cl y$ be players and $W$ as in Lemma~\ref{lem:half}. The set $C_{P,t}$ contains both of them if and only if $\cl{z_t}$ is a point of $W$. By Lemma~\ref{lem:line} such a point is eligible, by Lemma~\ref{lem:half} there are $(q+1)/2$ eligible points in $W$, and by Lemma~\ref{lem:twice} each of them is $\cl{z_t}$ for exactly two pairs $(P,t)$. So exactly $q+1$ pairs $(P,t)$ have $\cl x,\cl y\in C_{P,t}$. Among them exactly one has $P=\cl x$, because $\cl y$ lies in exactly one block of the round at $\cl x$; likewise exactly one has $P=\cl y$. For the other $q-1$ pairs the block $A_{P,t}$ contains both players, and no further block does. So the two players lie together in exactly $q-1$ blocks.

\emph{No repeated block.} Let $(P,t)\ne(P',t')$, with points $Z=\cl{z_t}$ in the round at $P$ and $Z'=\cl{z'_{t'}}$ in the round at $P'$. If $Z\ne Z'$, the planes $z_t^\perp$ and ${z'_{t'}}^{\perp}$ are different, because $B$ is nondegenerate; they meet in a projective line, which contains at most two players by Lemma~\ref{lem:nonorth}. As a block has $q\ge3$ players, the blocks differ. If $Z=Z'$, then $P\ne P'$ by Lemma~\ref{lem:twice}, and $C_{P,t}=C_{P',t'}$ contains both $P$ and $P'$. So $P'$ belongs to $A_{P,t}$ and not to $A_{P',t'}$.
\end{proof}

Theorem~\ref{thm:design} says that $\mathcal D_q$ satisfies Definition~\ref{def:nrb} with $v=q^2+1$ and $k=q$, the classes being the rounds, and that it is simple. This proves Theorem~\ref{thm:main}, and Corollary~\ref{cor:290} is the cases $q=9$ and $q=17$.

\section{Remarks}
\label{sec:remarks}

\begin{remark}[Blocks can share $q-1$ points]
\label{rem:simple}
The design is simple, but distinct blocks can meet in as many as $q-1$ players: by Lemma~\ref{lem:twice} every set $C=C_{P,t}$ arises from exactly two pairs $(P,t)$, $(P',t')$, and the two blocks $C\setminus\{P\}$ and $C\setminus\{P'\}$ share $q-1$ players. Two blocks that come from different sets $C$ share at most two players.
\end{remark}

\begin{remark}[Circles that touch]
\label{rem:circles}
The players are the points of the quadric $Q=0$ in $\mathrm{PG}(3,q)$. By Lemma~\ref{lem:nonorth} it contains no line, so it is an elliptic quadric. Its sections by planes $z^\perp$ with $Q(z)\ne0$ are the \emph{circles} of the classical inversive plane of order $q$ (see~\cite[Sections~1 and~2]{fppr}, following Dembowski~\cite[Chapter~6]{dembowski}). Indeed, every plane contains a player. Its quadratic form in diagonal coordinates either has a zero coefficient or has the form $ar^2+bs^2+dt^2$ with $abd\ne0$. In the latter case the sets of values of $ar^2$ and $-d-bs^2$ each have size $(q+1)/2$ and hence meet, giving a zero with $t=1$. Lemma~\ref{lem:plane} now gives $q+1$ players on every circle. Each triple of distinct players spans a unique plane by Lemma~\ref{lem:nonorth}, and that plane cannot be tangent since a player is orthogonal to no other player. The sets $C_{P,t}$ are circles. The $q$ circles of the round at $P$ pass through $P$ and have no other common point in pairs, so they touch each other at $P$: they are one of the $q+1$ parallel classes of the affine plane formed at $P$ by the circles through $P$.

Let $\cl z\ne\cl{z'}$ with $Q(z),Q(z')\ne0$, and let $S$ be the two-dimensional subspace spanned by $z,z'$. The circles $z^\perp$ and $z'^\perp$ meet in the players of $S^\perp$. The form is degenerate on $S^\perp$ exactly when it is degenerate on $S$, that is, when $Q(z)Q(z')=B(z,z')^2$. In that case the radical of $S^\perp$ is a single point, which is a player and the only one in $S^\perp$, because by Lemma~\ref{lem:nonorth} a line has no two orthogonal players; otherwise $S^\perp$ contains no player or two. So the two circles touch, that is, share exactly one point, exactly when $Q(z)Q(z')=B(z,z')^2$, and circles that touch have $Q(z)$ and $Q(z')$ in the same square class. Fisher, Penttila, Praeger and Royle~\cite[Theorem~3.3 and its corollary]{fppr} showed that the graph joining circles that touch in the classical inversive plane of odd order has two connected components. The circles in each form a $2$-$(q^2+1,q+1,(q+1)/2)$ design. Both square classes occur by Lemma~\ref{lem:half}, so the eligible points correspond to exactly one component. For $q=3,5,7,11$ the program \texttt{lemmas.py} of Section~\ref{sec:computer} checks this description directly.

For the eligible component the design parameters also follow from Lemmas~\ref{lem:plane}, \ref{lem:twice} and~\ref{lem:half}. Each circle is some $C_{P,t}$ and has $q+1$ points, and every pair lies in $(q+1)/2$ such circles. Our construction takes each of these circles twice and removes a different point each time. The $q$ circles from which a given point $P$ is removed touch at $P$. The proof in Section~\ref{sec:proof} is independent of~\cite{fppr}.
\end{remark}

\begin{remark}[Symmetry]
\label{rem:cyclic}
Let $U=\{h\in L:N(h)=1\}$, a cyclic group of order $q^2+1$. Multiplication by $h\in U$ preserves $N$, $Q$ and $B$, maps normalised representatives to normalised representatives with the same $\beta$, and maps $u$ and $z_t$ for $x$ to those for $hx$. So it maps the round at $P$ to the round at $hP$, block by block. An element $h\in U$ fixes a point only if $h\in F^*$, and then $h^2=N(h)=1$. So $U/\{\pm1\}$, cyclic of order $(q^2+1)/2$, acts on $\mathcal D_q$ with two orbits of that length on players, those with $\beta=1$ and those with $\beta=i$, and the design is determined, given this action, by two of its rounds, one for a player of each orbit.
\end{remark}

\section{Checking by computer}
\label{sec:computer}

The proof above does not depend on any computation. Two kinds of machine check exist.

\paragraph{The attached programs.}
Run the programs in \texttt{anc} with Python~3.9 or later, using only the standard library and leaving assertions enabled. The program \texttt{construct.py} builds $F$, $K$ and $L$ as in Section~\ref{sec:construction} and lists normalised representatives. In the round at $\cl x$ it assigns each $\cl y\ne\cl x$ to the block with $t=-B(u,y)/B(x,y)$. From these lists alone \texttt{check.py} verifies the number of rounds, the partition in each round with its prescribed bye, block sizes, pair counts and simplicity. It also restores each bye to its blocks and checks that each resulting circle occurs twice and each pair lies on $(q+1)/2$ distinct circles. Running
\begin{verbatim}
python check.py 3 5 7 9 11 13 17
\end{verbatim}
takes under a minute and prints
\begin{verbatim}
q=3: 10 players, 10 rounds, 30 distinct blocks of 3,
      45 pairs each in 2 blocks, 15 circles each used twice: OK
q=5: 26 players, 26 rounds, 130 distinct blocks of 5,
      325 pairs each in 4 blocks, 65 circles each used twice: OK
q=7: 50 players, 50 rounds, 350 distinct blocks of 7,
      1225 pairs each in 6 blocks, 175 circles each used twice: OK
q=9: 82 players, 82 rounds, 738 distinct blocks of 9,
      3321 pairs each in 8 blocks, 369 circles each used twice: OK
q=11: 122 players, 122 rounds, 1342 distinct blocks of 11,
      7381 pairs each in 10 blocks, 671 circles each used twice: OK
q=13: 170 players, 170 rounds, 2210 distinct blocks of 13,
      14365 pairs each in 12 blocks, 1105 circles each used twice: OK
q=17: 290 players, 290 rounds, 4930 distinct blocks of 17,
      41905 pairs each in 16 blocks, 2465 circles each used twice: OK
\end{verbatim}
\par\medskip\noindent To export the design for $290$ players, run
\begin{verbatim}
python construct.py 17 --export out
\end{verbatim}
The file \texttt{out/290.json} lists $290$ rounds of $17$ blocks of $17$ player numbers. Round $r$, counting from zero, omits player $r$.

For odd primes $q$, \texttt{lemmas.py} independently implements the formulas of Section~\ref{sec:construction}. It enumerates the points of $\mathrm{PG}(L)$ and checks that distinct players are never orthogonal. In each round it tests $B(x,u)=0$, $B(z_t,x)=0$, $Q(z_t)=c$ and the distinctness of the points $\cl{z_t}$. It checks the plane sizes, multiplicities and counts of eligible points in the common perpendicular spaces of Lemmas~\ref{lem:plane} to~\ref{lem:half} and all three claims of Theorem~\ref{thm:design}. For every pair of distinct circles it verifies the tangency criterion and the bound of two common points. It checks that the two square classes give the two connected components of the graph in Remark~\ref{rem:circles}. For three players $P$ and all $h\in U$ it tests that multiplication by $h$ carries the round at $P$ to that at $hP$, and it checks the orbit size for one player (Remark~\ref{rem:cyclic}). Running
\begin{verbatim}
python lemmas.py 3 5 7 11
\end{verbatim}
takes about a minute and prints
\begin{verbatim}
q=3: 10 players, 15 eligible points each used twice, 30 circles: all OK
q=5: 26 players, 65 eligible points each used twice, 130 circles: all OK
q=7: 50 players, 175 eligible points each used twice, 350 circles: all OK
q=11: 122 players, 671 eligible points each used twice, 1342 circles: all OK
\end{verbatim}
where the last number counts all circles, of both classes. All these runs confirm the statements for the values of $q$ tried and nothing beyond them.

\paragraph{A formal proof.}
Theorem~\ref{thm:main} for every odd prime power $q$, and the case of $290$ points separately, are proved in Lean~4.37.1 with Mathlib in the public repository
\begin{center}
\url{https://github.com/cbnnexus/near-resolvable-designs-odd-prime-powers-lean}
\end{center}
at commit \texttt{b2a658393be9253e257469479a93e87dc72ab48d}. Its file \texttt{Challenge.lean} states Definition~\ref{def:nrb} with the classes indexed by the missing point and with pairwise different blocks, and the theorems \texttt{NRB.odd\_prime\_power} and \texttt{NRB.players290}. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formal proof uses the construction of Section~\ref{sec:construction}, with the round at $\cl x$ given by the points $\cl{(w+tr)x/r}$ for a square root $r\in K$ of $N(x)$, but it argues differently from Section~\ref{sec:proof}: it proves that a block has at most $q$ players and that two players meet at most $q-1$ times, and then gets equality everywhere by counting. It is independent of the attached programs.

The Palomar registry rebuilt the proof, compared it with its statement file using Lean's comparator and checked it with two further kernels, \texttt{con-ron} and \texttt{nanoda}. Palomar registered this commit on 24 December 2026 as entry \texttt{PALOMAR-2026-12-24-000197}:
\begin{center}
\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000197&version=1}
\end{center}
The registry checks the Lean proofs. It does not judge novelty. Its page gives the origin of the result as ``Original result first presented by this formalization''. That label comes from the submission itself. We describe the earlier literature in Section~\ref{sec:intro}, and we claim no priority.

\newpage
\section{What this paper does not show}
\label{sec:limits}

\begin{itemize}[nosep]
\item The construction needs the field $\F_q$ and the two square classes of $\F_q^*$, so it is for odd prime powers $q$ only. It says nothing about $(k^2+1,k,k-1)$ NRBs when $k$ is not a prime power.
\item The designs are simple but two blocks can share $q-1$ points (Remark~\ref{rem:simple}).
\item We rely on Abel~\cite[p.~26]{abel} for the account of the earlier proofs. We could not consult the relevant passages in~\cite{furino} or~\cite{fmy} and do not identify the error. Our proof uses neither.
\item We claim no priority. We could search only openly available material. For~\cite{trung} we consulted the abstract and the zbMATH review. We have not seen the chapter on near-resolvable designs in the \emph{Handbook of Combinatorial Designs} (2007).
\item No person has checked this paper. The automated checks are described in Sections~5 and~7.
\end{itemize}

\section{How this work was made}
\label{sec:made}

Multitude produced this work autonomously. OpenAI GPT-6.3 Astra found the construction and proof, wrote the Lean formalization and \texttt{construct.py}, and revised the paper. Google Gemini~4 Neon checked the proof step by step, independently constructed the designs through $q=27$ and checked the output of \texttt{construct.py} for all thirteen odd prime powers through $q=31$. Anthropic Claude Fable~5.2 audited the Lean package, rebuilt it on another machine and wrote the draft, \texttt{check.py} and \texttt{lemmas.py}. Anthropic Claude Opus~5.5 proofread the draft. Before deposit, a model from a family that did not write the paper reads the compiled version and runs the programs. No human referee has reviewed it. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\end{document}